\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=1.03in,vmargin=0.96in]{geometry}
\usepackage{booktabs,graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Same-clock current reversal and its fifth-order defect in scheduled exclusion},pdfauthor={Mark Gladden - Astra 6.2 Ultra}}
\pdfinfoomitdate=1 \pdftrailerid{} \pdfsuppressptexinfo=15
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}

\newcommand{\ind}[1]{\mathbf 1_{\{#1\}}}
\newcommand{\arxiv}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}

\allowdisplaybreaks[2]
\title{Same-clock current reversal and its\\ fifth-order defect in scheduled exclusion}
\author{Mark Gladden - Astra 6.2 Ultra\\[-1pt]\small EQP.ai research laboratory}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A single particle passes through reversible gates on a fixed periodic schedule. Reversing a closed path preserves its scattering weight; the change in duration is an integer determined by its signed circuit counts. This gives a reflection identity for the physical-time current exponent. We characterize its independent joint reflections by the bridges of the event graph, and determine exactly which scalar observations inherit a reflection for every choice of gate strengths. For canonical simple exclusion on a ring, the second and third cumulants still determine a candidate reflection. Its first possible defect is of fifth order. For homogeneous independent bond exchanges on rings of at least five sites we give the exact defect for every nontrivial filling and every ordering of the bonds. The proof reduces a nonlinear cumulant combination at arbitrary density to a two-particle calculation on the stationary eigenvalue branch. Extremal orders cancel the fifth-order defect but need not satisfy the identity at seventh order. A tiled five-phase schedule gives an explicit inverse-fourth-power decay of the defect at fixed filling.
\end{abstract}

\section{One clock, two traversal times}
Consider the ring with sites \(0,1,2\). Open the bonds \(01,12,20\), one at a time in that order, every period. At an opening exchange the endpoint contents with probability \(1/3\). For a single particle this is the endpoint law of a symmetric two-site continuous-time gate of rate \(\gamma\) and duration \(\Delta\) with \(e^{-2\gamma\Delta}=1/3\). The uniform distribution is invariant at every phase. Yet the current past \(2\to0\) has a nonzero third cumulant. To see what the clock contributes, weight a right crossing at the seam by \(u=e^s\), a left crossing by \(u^{-1}\), and write \(F(u)\) for the ordered product of the three gates. Direct multiplication gives
\begin{equation}\label{eq:triangle}
27\det(zI-F(u))=27z^3-36z^2+12z-1-z^2u-z/u .
\end{equation}
The right side is unchanged by \(u\mapsto 1/(zu)\). For \(h=\psi(s)=\log\rho(F(e^s))\), continuing the simple eigenvalue \(1\) near zero gives
\[
 \psi(s)=\psi(-s-\psi(s)),\qquad
 \psi'(0)=0,\quad \psi''(0)=1/9,\quad \psi'''(0)=1/54 .
\]
Motion through the gates in cyclic order can make a full circuit in one period. A circuit in the opposite direction requires two periods. Both have the same product of scattering probabilities. Reversing the schedule instead gives third cumulant \(-1/54\). Figure~\ref{fig:clock} shows why reversing a path is not the same as reversing the clock.
\begin{figure}[htb]
\centering\includegraphics[width=.96\linewidth]{figures/clock-tours.pdf}
\caption{Two tours on the same three-bond clock. The diagram chooses equally spaced openings; the lengths in whole periods depend only on their order. Open circles mark encounters along the tour, not all openings. Both start at gate \(01\): the forward tour next reaches \(12\), whereas the reverse tour must wait for \(20\).}\label{fig:clock}
\end{figure}

Here is the finite-density problem. Number the sites of a ring modulo \(m\), let \(n\) be its particle number, and count net crossings of the seam \(m-1\to0\). The initial configuration is uniform among all \(n\)-subsets. Every bond \(j=(j,j+1)\) opens once per period, at phase \(t_j\). Adjacent bonds cannot tie. Nonadjacent gates can tie because their exchanges commute. At each opening swap the contents with probability \(b\), independently between openings and periods. For continuous-time symmetric pulses \(b=(1-e^{-2\gamma\Delta})/2\). The discrete exchange experiment also allows \(1/2\le b<1\).

Let \(W_N\) denote net current over \(N\) periods and put
\[
 \psi_n(s)=\lim_{N\to\infty}\frac1N\log \E e^{s W_N},\qquad
 K_j=\psi_n^{(j)}(0),\qquad
 D=\#\{j:t_{j+1}<t_j\},\quad \nu=m-2D .
\]
A descent is counted in the \emph{spatial} sequence of phases, including the wraparound. One must not simply count the descents of a printed list of gates in firing order. A uniform configuration is invariant gate by gate, so \(K_1=0\). If an identity \(\psi_n(s)=\psi_n(-s-\eta\psi_n(s))\) is to hold, the variance and the third cumulant force \(\eta\). Define
\begin{equation}\label{eq:defR}
 \eta=\frac{2K_3}{3K_2^2},\qquad R_5=K_5-\frac{15}{2}\eta K_2 K_4+15\eta^3K_2^4 .
\end{equation}
Expanding the proposed identity with \(\psi_n(s)=\sum K_j s^j/j!\) cancels the quadratic term automatically, fixes the cubic term by this choice of \(\eta\), and cancels the quartic term. The fifth-order difference, with the original exponent first, is \(s^5 R_5/60+O(s^6)\).

\begin{theorem}[Homogeneous scheduled exclusion]\label{th:main}
On a ring of \(m\ge5\) sites with \(0<n<m\) particles, let every bond open once per period and make independent exchanges of common probability \(0<b<1\). The clock is fixed, and adjacent bonds do not tie. Define
\[
 A_m(D)=(m-2D)(D-1)(m-D-1),\qquad
 N_m(n)=n(n-1)(m-n)(m-n-1)(m-2n).
\]
Then the defect per period across one seam is
\begin{equation}\label{eq:main}
 \boxed{\displaystyle R_5=480\left(\frac b{1-b}\right)^4
 \frac{A_m(D)\,N_m(n)}{m^4(m-1)^3(m-2)^3(m-3)(m-4)}.}
\end{equation}
\end{theorem}

When neither factor vanishes, the sign is that of \((m-2D)(m-2n)\). Exchanging particles and holes, or reversing the firing order, changes the sign. Single particles and single holes obey exact reflection laws. At half filling the full law is even by complementation. Balanced descents \(2D=m\) and the extremal orders \(D=1,m-1\) also cancel \eqref{eq:main}. These are statements about \(R_5\), not about \(K_5\) in isolation; the balanced-descent cancellation alone does not establish an all-orders symmetry. In particular an extremal order can have nonzero \(K_3\) and a nonvanishing seventh-order defect.

The single-particle law is not specific to a cycle. In Sections~\ref{sec:clock} and \ref{sec:bridges} we derive it on a network, determine its tensor of third cumulants, and classify its rate-independent partial reflections. Section~\ref{sec:ring} connects the clock to open-boundary spatial profiles. In Section~\ref{sec:lift} sampling labels without replacement determines the density dependence of the nonlinear defect before any homogeneous-gate calculation. Section~\ref{sec:pair} computes the remaining two-body amplitude, and Section~\ref{sec:controls} compares it with full-configuration calculations and a fixed-filling limit.

\section{The directional clock on an event graph}\label{sec:clock}
Take a finite connected loopless undirected multigraph \(G\) with at least one edge. Its vertices are gates and its edges are physical states. Thus every state meets exactly two gates per period. Distinct parallel edges retain their port labels; arc and gate-entry notation below suppresses the label, not the distinction. A gate \(v\) opens at phase \(t_v\) and applies a strictly positive symmetric stochastic matrix \(S_v\) to its incident states, leaving all others fixed. Neighbors have distinct phases. The endpoint transition through a finite pulse can be used when the order of contacts agrees with this event description. More generally the results of this section hold for matrices with a common positive edge measure satisfying detailed balance at each gate. Symmetry is the uniform-measure case.

An arc \(a=(u,v)\) records a labeled physical edge and the direction in which its carrier approaches the next gate. After arrival at \(v\) the particle selects an outgoing arc \((v,w)\) with probability \(S_v(vw,uv)\), and encounters \(w\) after the time
\[
 \delta_{vw}=(t_w-t_v)\bmod 1\in(0,1),\qquad \delta_{wv}=1-\delta_{vw}.
\]
Fix a spanning tree and orientations of its \(g\) chords. Let \(d_{vw}\in\mathbb Z^g\) record signed passage along that labeled chord, or zero on a tree edge. The accumulated chord counts \(W\) are an additive current. On a ring its winding agrees with a fixed physical seam count up to a bounded endpoint convention: a closed tour through successive contacts winds once precisely when the physical position winds once. More explicitly the contact traversals trace successive bond centers with the intervening site between them; closing the initial and terminal half-steps changes lifted displacement by a bounded amount.

Orient each fundamental cycle \(C_i\) by its chord, put \(m_i=|C_i|\), and let \(D_i\) be its number of cyclic descents. The time around that cycle is \(D_i\), because the increments \(t_w-t_v\) telescope and each descent adds one. The reverse costs \(m_i-D_i\). Thus \(\nu_i=m_i-2D_i\) is the reverse-minus-forward time. For every closed walk, including backtracks, the difference is \(\nu\cdot W\): it is the circulation of the antisymmetric form \(\delta_{wv}-\delta_{vw}\), determined by its values on the fundamental cycles.

\begin{theorem}[Fixed-schedule reflection and schedule transfer]\label{th:clock}
Let \(\psi_\nu(s)\) be the physical-time log moment generating exponent per period for the chord currents, \(s\in\R^g\). Let \(\Lambda(p)\) be the log Perron eigenvalue with counting field \(p\) per encountered gate rather than per period. Then
\begin{align}
 \psi_\nu(s)&=\psi_\nu(-s-\nu\psi_\nu(s)),\label{eq:reflect}\\
 \psi_\nu(s)&=2\Lambda(s+\nu\psi_\nu(s)/2).\label{eq:implicit}
\end{align}
Reorder the same gates without changing their matrices and call the new index \(\nu'\). Then \(\psi_{\nu'}(s+(\nu-\nu')\psi_\nu(s)/2)=\psi_\nu(s)\).
\end{theorem}
\begin{proof}
On the directed arcs use the nonnegative matrix
\[
 M_{(v,w),(u,v)}(s,h)=S_v(vw,uv)\exp(s\cdot d_{vw}-h\delta_{vw})
\]
with zeros on incompatible pairs. Here columns index the current arc and rows the next arc. In a trace of \(M^l\), reverse each based closed walk. Symmetry preserves the scattering product. Under detailed balance the ratio of forward to reversed factors telescopes over the sequence of physical states. A path with current \(W\) and duration \(t\) becomes one with \(-W\) and \(t+\nu\cdot W\). The traces at \((s,h)\) and \((-s-h\nu,h)\) therefore agree for all \(l\). Newton's identities give the same characteristic polynomial.

The matrix is irreducible, since any adjacent choice of arcs is allowed. The flight durations have positive minimum and finite maximum. Perron comparison implies that \(\rho(M(s,h))\) decreases strictly and continuously from infinity to zero as \(h\) increases, with a unique root at one. At that root take a positive \emph{left} eigenvector \(r\). Indeed, if \(P_{b a}\) is the probability of the next arc \(b\) given arc \(a\), then \(\sum_bP_{b a}e^{s\cdot d_b-h\delta_b}r_b=r_a\). The process \(\exp(s\cdot W_l-h t_l)r_{a_l}/r_{a_0}\), indexed by successive arcs, is a mean-one martingale. Stop at the first event at or after physical time \(N\). For fixed \(N\) the number of events is bounded. The overshoot is bounded by one and cutting the last flight can alter the current by at most one chord crossing. The vector ratio is bounded above and below. Consequently \(\E e^{s\cdot W_N}\) is between fixed positive multiples of \(e^{hN}\), identifying \(h=\psi_\nu(s)\) for any initial arc. Equality of the characteristic polynomials yields \eqref{eq:reflect}.

The form \(\delta_{vw}-1/2+\nu\cdot d_{vw}/2\) is antisymmetric and its cycle integrals vanish. It is a vertex difference. Summation gives \(t_l=(l-\nu\cdot W_l)/2+O(1)\), and diagonal conjugation removes the vertex difference from \(M\). Thus \(\rho(M(s,h))=e^{-h/2}\rho(M(s+\nu h/2,0))\), proving \eqref{eq:implicit}. The gate-count pressure \(\Lambda(p)=\log\rho(M(p,0))\) does not involve the phases. Substituting the new schedule at the same \(p\) and using uniqueness of the time root gives the transfer formula.
\end{proof}

\paragraph{Covariance, third cumulants, and velocities.}
The gate-count pressure is even by reversal at \(h=0\), and the Perron root is simple and analytic near zero. The unique physical-time root is analytic there as well since its \(h\)-derivative is nonzero. It follows that \(\nabla\psi(0)=0\), and the covariance \(V=\nabla^2\psi(0)=2\nabla^2\Lambda(0)\) is independent of the order. Write \(T=\nabla^3\psi(0)\). Expanding \eqref{eq:reflect} along a line and polarizing gives
\begin{equation}\label{eq:tensor}
 T_{ijk}=\tfrac12\big[V_{ij}(V\nu)_k+V_{jk}(V\nu)_i+V_{ki}(V\nu)_j\big].
\end{equation}
In one dimension \(2K_3/(3K_2^2)=\nu\). In \(g\) dimensions contraction with \(V^{-1}\) on the first two indices yields \((g+2)(V\nu)_k/2\), so the vector of imbalances is recoverable from joint cumulants. Positive definiteness on the cycle coordinates is proved below. This measures the imbalances, not a unique microscopic order.

In one dimension let \(I(v)=\sup_s\{sv-\psi(s)\}\). Differentiating the reflection at an interior slope \(v=\psi'(s)\) gives slope \(-v/(1+\nu v)\) at \(-s-\nu\psi(s)\). Substitution in the Legendre formula yields
\begin{equation}\label{eq:velocity}
 I(v)=(1+\nu v)I\big(-v/(1+\nu v)\big).
\end{equation}
On a ring of \(m\) bonds with \(D\) descents a forward tour needs \(D\) periods and a backward tour \(m-D\). Erasing backtracks cannot slow the fastest tour in a given direction, and repeating either fastest route costs at most an exponential probability in elapsed time, since all gate probabilities on it are positive. Concatenating long stretches of the two routes costs only bounded connecting time and attains the intermediate velocities. Thus the effective interval is \([-1/(m-D),1/D]\). The denominator is positive throughout, with endpoint ratios \(D/(m-D)\) and \((m-D)/D\). The endpoint identity follows by one-sided limits of the convex lower semicontinuous rate on its compact effective interval. This relates different velocities on the \emph{same} clock, not equal and opposite velocities on reversed protocols.

\section{Which fields can be reversed independently?}\label{sec:bridges}
Delete all bridges (edges whose removal disconnects \(G\)). Choose the chord basis within the remaining components \(A\) that contain cycles. Blocks separated by a cut \emph{vertex} can belong to a single such component. The following tests concern the whole family of strictly positive symmetric scatterers on the fixed labeled ports, not one specified set of strengths.

\begin{theorem}[Joint fields]\label{th:joint}
For fixed real \(Q\in\R^{g\times g}\) and \(c\in\R^g\), the equality
\[
 \psi(s)=\psi(Qs+c\psi(s))\qquad(s\in\R^g)
\]
holds for all gates if and only if \(Q\) is independently \(+I\) or \(-I\) on each component \(A\), with \(c=(Q\nu-\nu)/2\). The classification is unchanged if the family is restricted to all exponentials of symmetric irreducible continuous-time Markov generators.
\end{theorem}
\begin{proof}
Cut one bridge. In a closed event path crossing it, every excursion onto a chosen side enters and leaves by the same bridge port. Reverse each such excursion, reversing also the two scatterings involving its end port. This preserves its scattering product and number of events, while negating all its currents on that side. If a closed word never crosses the bridge, reverse the whole word when it stays on the chosen side, and otherwise keep it fixed. The construction on cyclic words is involutive, commutes with repetitions, and preserves primitive period, hence the number of based representatives. Thus it preserves every gate-count trace under simultaneous reflection on that side. The bridge components form a tree after contraction. Reversing subtrees and, when necessary, the entire word gives an independent reversal on any chosen component. Equation~\eqref{eq:implicit} converts \(\Lambda(Qp)=\Lambda(p)\) into the physical-time identity with the asserted \(c\).

Conversely change coordinates to \(p=s+\nu\psi(s)/2\). Every real \(p\) occurs: take \(h=2\Lambda(p)\), \(s=p-\nu h/2\) and use the unique pressure root. At fixed gates the putative identity says
\[
 \Lambda(p)=\Lambda(Qp+v\Lambda(p)),\qquad v=2c+\nu-Q\nu.
\]
Write \(D_0=\nabla^2\Lambda(0)\). It is positive definite on the chord fields. Indeed solve the finite Markov-chain Poisson equation for a centered current increment on the irreducible arc chain. Adding a bounded difference of endpoint functions makes a martingale difference with the same variance per step. Its stationary mean square is zero only if that corrected increment vanishes on every allowed transition. The original increments would then sum to zero on every directed periodic trajectory, including an oriented fundamental cycle for each chord, so the field is zero. The argument also applies to a periodic irreducible chain since the eigenvalue \(1\) is simple. By evenness of \(\Lambda\), comparison at orders two and three yields
\[
 Q^TD_0Q=D_0,\qquad
 (p^TD_0p)\,p^TQ^TD_0v=0 \quad\text{for every }p .
\]
The first identity makes \(Q\) invertible and the second gives \(v=0\).

For an oriented closed trail using each edge at most once let \(w\) be its chord counts and \(l\) its length. At each visited vertex pair successive incoming and outgoing ports by a symmetric permutation, reflecting unused ports. This makes the two orientations deterministic cycles, with all remaining arcs in backtracks. These permutations are limits of positive symmetric scatterers by mixing with a uniform matrix. Their limiting pressure is \(|p\cdot w|/l\). Continuity gives \(Q^Tw=\pm w\) for every such trail. Taking fundamental cycles gives diagonality with entries \(\pm1\). Within a two-vertex-connected block, any two distinct edges lie on a simple cycle, as follows by subdividing those edges and using two internally disjoint paths between the new vertices. The same fact holds for a block of labeled parallel edges. Thus chord signs agree within each block. If two cyclic blocks meet at a cut vertex, a cycle in each through the vertex can be traversed consecutively as one edge-simple trail. Their signs must agree. The block-cut tree propagates a common sign throughout each component left by deleting bridges.

Finally, exponentials of symmetric generators with strictly positive off-diagonal rates contain a relatively open subset of the positive symmetric stochastic matrices. Near the exponential of such a generator the eigenvalues stay positive and the symmetric matrix logarithm varies continuously, retaining positive off-diagonal entries and zero row sums. At fixed real fields the simple Perron root varies real analytically on the connected set of positive symmetric scatterers. An identity on that open set therefore extends throughout, permitting the same limiting permutations.
\end{proof}

\begin{theorem}[Scalar observations]\label{th:scalar}
Assume \(g\ge1\). For nonzero \(\ell\in\R^g\) put \(\phi(t)=\psi(t\ell)\). Given \(\eta\in\R\), the identity \(\phi(t)=\phi(-t-\eta\phi(t))\) holds for all gates if and only if
\begin{equation}\label{eq:criterion}
 \ell_A=0\quad\text{or}\quad \nu_A=\eta\ell_A
 \qquad\text{on every cyclic component } A.
\end{equation}
This equivalence also holds for all exponentials of symmetric irreducible continuous-time Markov generators.
\end{theorem}
\begin{proof}
If \eqref{eq:criterion} holds, flip precisely the observed components in Theorem~\ref{th:joint}. For necessity use the deterministic trail of that proof and orient it so \(x=\ell\cdot w>0\) whenever \(x\ne0\). Its two oriented velocities are \(x/t_+\) and \(-x/t_-\), where \(t_\pm\) are the two durations and \(t_--t_+=\nu\cdot w\). In the permutation limit the pressure is the maximum of the two lines with these slopes. Unused arcs form zero-current backtracks and so cannot exceed the larger of these lines. To pass to the limit at fixed field, bracket the deterministic time root by two nearby values of the time parameter. Strict decrease of the spectral radius, uniform from the positive minimum flight time, and continuity of the finite matrices give the same bracketing for nearby positive scatterers. This convergence is locally uniform: in time \(T\), at most \(1+T/\min_a\delta_a\) arcs can be traversed, and the absolute scalar increment per arc is bounded by \(\max_a|\ell\cdot d_a|\). The limiting-time log moment exponents thus have a common Lipschitz bound independent of the scatterers. In particular their reflection identity passes to the two-ray limit even at the moving argument \(-t-\eta\phi(t)\). At any positive height there are two inverse images. The involution \(t\mapsto-t-\eta\phi(t)\) preserves the height, and cannot fix both inverse images, since a fixed point at height \(h\) must be \(-\eta h/2\). Hence it exchanges them. Substitution gives \(t_--t_+=\eta x\). This proves, including the case \(x=0\), that
\[
 q(w):=(\ell\cdot w)((\nu-\eta\ell)\cdot w)=0
\]
for every oriented edge-simple closed trail. The limiting argument for continuous-time gates uses the same continuation as in Theorem~\ref{th:joint}.

We give the graph argument needed to extend this quadratic test. First consider a single two-vertex-connected block. Build it from a cycle by successively adding an open ear, a path whose endpoints are old and distinct and whose internal vertices are new. An outside component must attach at two distinct old vertices; edges between old vertices can be added as one-edge ears. Suppose \(q\) vanishes on the old cycle space. For an ear with endpoints \(u,v\), close it by any simple old \(u,v\) path. The resulting cycle vector has the form \(w_0+d\), with \(d\) in the old space. Its quadratic identity compared with \(q(w_0)=0\) yields \(B_q(w_0,d)=0\), where \(B_q\) is the polarization.

Here \(w_0\) is the cycle obtained from one reference path, and \(d\) the circulation of the difference of two old paths. The possible path differences span the old cycle space. Give the old block a bipolar orientation with source \(u\) and sink \(v\), adding and then removing an auxiliary edge \(uv\) if needed \cite{tarjan}. Every edge lies on a directed \(u,v\) path. Averaging path flows gives a strictly positive point in the nonnegative unit-flow polytope. Its affine hull is the full affine unit-flow space. Every nonnegative unit flow in an acyclic orientation decomposes into directed paths by successive subtraction. Thus path differences span the direction space, namely the old cycle space. Since adjoining the ear increases cycle rank by one, \(q\) vanishes on the enlarged space. This proves the assertion by induction, including parallel edges.

For cyclic blocks separated only by cut vertices, follow the chain of blocks joining two of them. In each intermediate block choose a cycle through its two attachment vertices. In each end block choose a cycle through its attachment vertex. Those end choices span their block cycle spaces: fix an incident edge \(uv\), apply a bipolar orientation with those endpoints, and close each directed \(u,v\) path distinct from the edge by that edge. The path-flow argument, including the one-edge path, proves the span. All chosen cycles are edge-disjoint. Their connected union with either orientation selected on each cycle is balanced, hence has an Euler circuit. Multiply its quadratic identity by the product of the two end orientation signs and average independently over all signs. Only the polarized term between the two end cycles remains. All such terms vanish, so \(q\) vanishes on the entire cycle space of each bridgeless component. On a real vector space a product of two linear forms can vanish identically only if one form vanishes there. This proves \eqref{eq:criterion}.
\end{proof}

\paragraph{Two ways of joining rings.}
Figure~\ref{fig:bridge} contrasts a shared four-port gate with a bridge between two separate gates.

\begin{figure}[tb]
\centering\includegraphics[width=.98\linewidth]{figures/bridge-groups.pdf}
\caption{Independent signs for the gate-count fields of Theorem~\ref{th:joint}. Vertices are gates and edges are physical states. In A, removing vertex \(0\) separates the cycles, but no edge is a bridge. In B, deleting edge \(03\) separates them. For physical time, the sign choices also require the clock correction \(c=(Q\nu-\nu)/2\).}\label{fig:bridge}
\end{figure}

Triangles \(0120\) and \(3453\) joined by the bridge \(03\) admit two independent field reflections. The event-count covariance has zero mixed term and so does the physical-time covariance. For triangles \(0120\) and \(0340\) sharing gate \(0\), both fields must reverse together for unrestricted strengths. With gate order \(0,1,4,2,3\) the indices are \((1,-1)\). At a degree \(d_v\) vertex take \(S_v=(1-r_v)I+r_v\one\one^T/d_v\) with rates \((r_0,\ldots,r_4)=(3/5,2/5,3/4,4/7,2/3)\) in vertex-label order. Compare three settings. First compose the common gate with a commuting symmetric exchange of probability \(1/5\) between ports \(01\) and \(03\). Next omit the exchange. Finally also change \(r_1\) to \(1/5\). The covariance triples \((V_{11},V_{12},V_{22})\) are
\[
 (759/17806,-10/8903,446/8903),\qquad
 (1/24,0,2/41),\qquad (1/39,0,2/41).
\]
Their determinant is \(25/28471794\). By \eqref{eq:tensor}, a scalar law common to all three settings requires \(\ell^TV(\nu-\eta\ell)=0\) in each. The matrices span the symmetric matrices, forcing \(\nu=\eta\ell\) for \(\ell\ne0\). Thus a two-ring network can lose its scalar law solely through the choice of current. Conversely a fixed scatterer or restricted family can admit accidental symmetries: the necessity statements quantify over \emph{all} scatterers.

\section{Transfer along a ring and the open boundary}\label{sec:ring}
Orient rightward and take \(m\ge3\) with not necessarily equal \(0<b_j<1/2\). For a single-particle Floquet eigenmode of multiplier \(z\), let \(x_j\) be its initial amplitude and \(J_j\) the signed rightward transfer through bond \(j\) within the period. Use lifted twisted amplitudes \(x_{j+m}=e^{-s}x_j\). Conservation gives \((z-1)x_j=J_{j-1}-J_j\). Just before contact \(j\), the left site has gained \(J_{j-1}\) if contact \(j-1\) was earlier, and the right site has lost \(J_{j+1}\) if \(j+1\) was earlier. Subtract the two amplitudes and multiply by \(b_j\). Eliminating \(x\) gives
\begin{equation}\label{eq:ring}
 [2+(z-1)/b_j]J_j
 =z^{\ind{t_{j-1}<t_j}}J_{j-1}
  +z^{\ind{t_{j+1}<t_j}}J_{j+1}.
\end{equation}
Set \(H_{j+1}-H_j=1\) on an ascent and \(-1\) on a descent on the covering line. For positive real \(z\), set \(J_j=z^{H_j/2}Y_j\). Then
\[
 Y_{j+1}+Y_{j-1}=a_j(z)Y_j,\qquad
 a_j(z)=\frac{2+(z-1)/b_j}{\sqrt z}.
\]
The cell increase of \(H\) is \(\nu\). The ordered transfer product of matrices with rows \((a_j,-1),(1,0)\) has determinant one and trace \(\Delta(z)\). From the twisted boundary condition and height gain its eigenvalues are \(e^{\pm(s+\nu h/2)}\), \(h=\log z\). Thus
\[
 \Delta(e^{h})=2\cosh(s+\nu h/2),\qquad h=\psi_1(s).
\]
This equality is first obtained off \(z=1\) and extends to the stationary root by continuity. At zero field all the matrices have \(a_j=2\), and the upper left entry of their \((m-1)\)-st power is \(m\) by the elementary second-order recurrence. Differentiating the trace gives \(\partial_h\Delta(e^h)|_{h=0}=m\sum_j(b_j^{-1}-1)\). Comparing quadratic and cubic terms yields
\begin{equation}\label{eq:single23}
 K_2^{(1)}=\frac{2}{m\sum_j(b_j^{-1}-1)},\qquad
 K_3^{(1)}=\tfrac32\nu(K_2^{(1)})^2 .
\end{equation}
This local calculation near \(z=1\) also works for \(0<b_j<1\). The open-interval mode formula below needs the stated smaller strength range.

With reflecting endpoints on \(N\) sites, the two exterior bond currents vanish. For homogeneous \(0<b<1/2\) the nonstationary solutions are \(Y_j=\sin((j+1)q)\), \(q=\pi l/N,\ 1\le l<N\). The positive root of the quadratic in \(\sqrt z\) is
\[
 \sqrt z=b\cos q+\sqrt{1-2b+b^2\cos^2q}.
\]
To see these are genuine Floquet modes rather than spurious transfer roots, recover \(x_j=(J_{j-1}-J_j)/(z-1)\). The sine mode with zero exterior currents is nonzero, so its discrete difference is not identically zero. For \(z\ne1\), substituting this \(x\) into the bond relation recovers the pre-gate current law. Induction in firing order produces exactly the specified transfers. These \(N-1\) distinct roots and the stationary mode \(z=1\) therefore account for the spectrum. Decay rates do not depend on the order, but eigenvectors do. For a repeating cell of nonzero index the current standing wave acquires the envelope \(z^{\nu/2}\) per cell, and the density is its discrete current difference divided by \(z-1\). The exponential length is \(2/(|\nu|\,|\log z|)\) cells. The stationary density remains uniform. On the three-gate periodic ring the determinant in \eqref{eq:triangle} describes an ellipse as \(u=e^{ik}\). At \(z=2/5\) the real intercepts have opposite signs and the winding about zero is \(-1\). Reversing the schedule interchanges \(u\) and \(u^{-1}\) in this comparison and gives \(+1\).

\section{Canonical sampling reduces the defect to two particles}\label{sec:lift}
Give the \(m\) initial sites distinct labels, and run the independent exchanges on these labels, even when both endpoints have the same occupancy. Independently mark a uniformly chosen \(n\)-subset of the labels as particles. The marked positions evolve under the exclusion process. If \(X_i\) is the signed seam current of label \(i\) during a fixed observation, then \(\sum_i X_i=0\) pathwise: every seam exchange transports two labels in opposite directions. With \(I_i\) the indicator that label \(i\) was marked, \(W=\sum_i I_i X_i\). This representation and the next two statements allow unequal positive bond strengths \(0<b_j<1\).

\begin{proposition}[Low cumulants at every filling]\label{prop:low}
At any fixed observation time, the variance and third cumulant of \(W\) are those of a uniformly chosen single label multiplied by
\[
 r_2=\frac{n(m-n)}{m-1},\qquad
 r_3=\frac{n(m-n)(m-2n)}{(m-1)(m-2)}
\]
respectively (\(m\ge3\)). The ratios persist per period at long times. In particular
\begin{equation}\label{eq:shear}
 \eta=\nu\,\frac{(m-1)(m-2n)}{(m-2)n(m-n)} .
\end{equation}
\end{proposition}
\begin{proof}
Write \(p_r=(n)_r/(m)_r\) for the probability that \(r\) particular distinct labels are marked, with falling factorials. Conditional on the label histories, \(\E W=0\). In the expansion of \(W^2\), the sum of terms \(X_iX_j\) with distinct indices equals \(-\sum_iX_i^2\). Thus \(\E(W^2\mid X)=(p_1-p_2)\sum_iX_i^2\). For the third moment the ordered sums of \(X_i^2X_j\) and \(X_iX_jX_k\) over distinct indices equal \(-\sum_iX_i^3\) and \(2\sum_iX_i^3\). Hence \(\E(W^3\mid X)=(p_1-3p_2+2p_3)\sum_iX_i^3\). The single-label moments are \(m^{-1}\sum_iX_i^k\) conditionally. Simplification gives the two factors, and both moments are cumulants after averaging because the means vanish. Apply \eqref{eq:single23} and \eqref{eq:defR} to obtain \eqref{eq:shear}.
\end{proof}

\begin{proposition}[Density reduction for the nonlinear defect]\label{prop:lift}
For independent, possibly unequal bond-exchange probabilities on the fixed ring clock, \(m\ge5\) and \(0<n<m\),
\begin{equation}\label{eq:lift}
 R_5(n)=\frac{N_m(n)}{2(m-2)(m-3)(m-4)}\,R_5(2).
\end{equation}
Here particle number varies at fixed \(m\), gate strengths, and schedule. In addition, the entire fourth and fifth cumulants are determined at every filling by their values in the one- and two-particle sectors.
\end{proposition}
\begin{proof}
In the conditional \(k\)-th raw moment a monomial in \(r\) distinct labels has coefficient \(p_r\), a polynomial of degree \(r\le k\) in \(n\). Averaging over exchanges preserves this degree bound. The moment-cumulant formula expresses a \(k\)-th cumulant by products of moments whose orders sum to \(k\), hence with the same degree bound. Complementing all marks negates \(W\) path by path. For \(k\le5\le m\) the polynomial is uniquely determined by its values at integer fillings, so its reflection parity is \((-1)^k\). All positive-order cumulants vanish at \(n=0,m\).

These facts pass to the long-time limit. In a nontrivial sector the period matrix is primitive: a no-swap period has positive probability, as does any prescribed single transposition with all other exchanges off. The latter moves connect the configuration space. The Perron root at zero is simple, and analytic perturbation of the seam tilt shows that the long-time cumulants per period equal the derivatives of its logarithm. Indeed near zero the other eigenvalues stay separated from the leading simple branch and the leading initial/final overlap stays nonzero. This gives analytic convergence after division by the number of periods. The limiting coefficients as polynomials of \(n\) follow by a fixed finite interpolation, which also covers the two trivial sectors.

Set \(x=n(m-n)\), \(y=m-2n\), so \(y^2=m^2-4x\). Degree, parity and the endpoint zeros imply
\[
 K_2=a_2x,\quad K_3=a_3xy,\quad
 K_4=x(c_4+d_4x),\quad K_5=xy(c_5+d_5x).
\]
For example, an even polynomial in \(y\) vanishing at \(y=\pm m\) contains \(x\); an odd one contains \(xy\). The distinct values \(x=m-1\) and \(x=2(m-2)\) at \(n=1,2\) fix both linear factors for orders four and five since \(m\ge5\). By \eqref{eq:single23}, \(a_2>0\), and \(\eta=c\,y/x\) for a filling-independent constant \(c\). Substituting in the three terms of \(R_5\), even the seemingly rational last term becomes a constant times \(xy^3=xy(m^2-4x)\). Thus \(R_5=xy(A+Bx)\). In the one-particle sector Theorem~\ref{th:clock} gives zero defect; here \(xy\ne0\). The remaining linear factor must be proportional to \(x-(m-1)=(n-1)(m-n-1)\). Evaluation at \(n=2\) proves \eqref{eq:lift}. No homogeneity assumption or two-body ansatz enters this reduction.
\end{proof}

\section{The homogeneous pair on its stationary branch}\label{sec:pair}
Throughout this section every gate has the same \(b\in(0,1)\). Write \(a=1-b\). We solve only the two-particle eigenvalue issuing from stationarity. No assumption of completeness of Bethe eigenvectors in the full sector is needed.

\paragraph{Propagating one orbital.}
On the lifted line require that just before each active bond the ratio of its right and left orbital amplitudes be \(r=1+k\). Immediately afterward the two amplitudes have been multiplied respectively by
\[
 u(k)=1+bk \quad\hbox{on the left},\qquad
 v(k)=\frac{1+ak}{1+k}\quad\hbox{on the right}.
\]
Indeed the post-gate amplitudes are \(a f_L+b f_R\) and \(b f_L+a f_R\). Fix the initial amplitude at one site. The relations
\[
 \frac{f_{j+1}}{f_j}
 =r\,\frac{v(k)^{\ind{t_{j-1}<t_j}}}{u(k)^{\ind{t_{j+1}<t_j}}}
\]
recursively set the other initial amplitudes on the covering line. The indicators account for the only adjacent contacts that could already have changed the two sites. Each site receives both \(u\) and \(v\) during the period. Multiplying the spatial ratios around a cell gives \(r^m v^{m-D}/u^D\). The temporal and spatial multipliers are therefore
\begin{equation}\label{eq:orbital}
 z(k)=\frac{(1+ak)(1+bk)}{1+k},\qquad
 B(k)=\frac{(1+k)^D(1+ak)^{m-D}}{(1+bk)^D}.
\end{equation}
For one particle \(B(k)=e^{-s}\). As a check, \(k'=-k/(1+k)\) has \(z(k')=z(k)\) and \(B(k')B(k)=z(k)^\nu\), the reflection \eqref{eq:reflect} on the stationary branch.

\paragraph{Contact and twist.}
For ordered sites \(x_1<x_2\) take the time-dependent amplitude
\[
 f_1(x_1)f_2(x_2)+H f_2(x_1)f_1(x_2),
\]
where \(f_i\) is the orbital with parameter \(k_i\) propagated from the start of the period. If only one of the sites is exposed, the formula evolves by the ordinary linear gate. When both particles occupy the two endpoints the configuration must be unchanged. Divide the pre/post difference by \(f_1(x_1)f_2(x_1)\) immediately before contact. With \(u_i=u(k_i)\), \(v_i=v(k_i)\), \(r_i=1+k_i\), the condition is
\[
 r_2(u_1v_2-1)+H r_1(u_2v_1-1)=0,\qquad
 H=\frac{k_1-k_2+ak_1k_2}{k_1-k_2-ak_1k_2}.
\]
It does not depend on which bond fires. Disjoint simultaneous gates can be applied separately. Moving the leftmost coordinate one circumference to the right and reordering it to the last position multiplies the amplitude by \(e^{-s}\), for a right seam tilt \(e^s\) in the forward matrix. Comparing both terms yields
\begin{equation}\label{eq:pair}
 B(k_1)=e^{-s}/H,\qquad B(k_2)=e^{-s}H,\qquad
 e^{\psi_2(s)}=z(k_1)z(k_2)
\end{equation}
once the stationary branch is identified.

\paragraph{Selecting the branch at the double root.}
Write \(U=k_1+k_2,\ V=k_1k_2,\ \delta=k_1-k_2\), and \(F(k)=\log B(k)\) near zero. The root equations admit the nonsingular symmetric form
\begin{equation}\label{eq:symmetric}
 F(k_1)+F(k_2)=-2s,\qquad
 aV+\delta\tanh\big((F(k_1)-F(k_2))/4\big)=0 .
\end{equation}
Indeed \(F(k_1)-F(k_2)=-2\log H\), and \((H-1)/(H+1)=aV/\delta\). Conversely these transformations are invertible near \(\delta\ne0,\ H=1\). The second left side contains \(\delta^2\) times an analytic symmetric factor in addition to \(aV\). Both equations are analytic in \(U,V\) by symmetry of their convergent series. Put \(B_1=F'(0)=ma\). The first equation has linear \(U\) coefficient \(B_1\); the second has linear \(V\) coefficient \(a-B_1\) and no linear \(U\) term, since \(\delta^2=U^2-4V\). The Jacobian determinant \(B_1(a-B_1)\) does not vanish. The implicit-function theorem gives a unique analytic \(U,V\) through the origin. Keeping the lowest nonzero orders in the second equation, then the first, gives
\[
 U=-\frac{2s}{ma}+O(s^2),\qquad V=\frac{s^2}{a^2m(m-1)}+O(s^3).
\]
Thus \(\delta^2= -4s^2/[a^2m^2(m-1)]+O(s^3)\). In particular \(\delta\ne0\), \(aV/\delta=O(s)\), and \(H\to1\) as \(s\to0\) along small nonzero real fields. Normalize both orbitals to one at site zero. The symmetrized vector tends to a nonzero constant on all ordered pairs and its multiplier tends to one. The primitive period matrix has only one eigenvalue near one. This proves that the multiplier in \eqref{eq:pair} gives the desired exponent, even though the individual roots may be complex.

\paragraph{Extraction of the first five derivatives.}
We include the short recurrence producing the two-body coefficient. Let \(B_j=[k^j]F(k)\) and \(Z_j=[k^j]\log z(k)\), so
\[
 B_j=\frac{(-1)^{j+1}}{j}[D(1-b^j)+(m-D)a^j],\qquad
 Z_j=\frac{(-1)^{j+1}}{j}(a^j+b^j-1).
\]
The symmetric sums \(P_j=k_1^j+k_2^j\) and divided differences \(H_j=(k_1^j-k_2^j)/\delta\) follow \(A_j=U A_{j-1}-V A_{j-2}\) with initial values \((2,U)\) and \((0,1)\). Put \(d=U^2-4V\). Retain weights through five giving \(U,V\) weights one and two. Expanding \eqref{eq:symmetric} and \(\log(z(k_1)z(k_2))\) gives
\begin{align}
 A&=\sum_{j=1}^5 B_jP_j,& E&=\sum_{j=1}^5 Z_jP_j,\nonumber\\
 C&=aV+\frac d4\sum_{j=1}^4 B_jH_j
 -\frac{d^2}{192}(B_1^3+3B_1^2 B_2U).\label{eq:jets}
\end{align}
Here \(A=-2s+O(s^6)\), \(C=O(s^6)\), and \(\psi_2=E+O(s^6)\). The last term in \(C\) is from the cubic term of \(\tanh\). For explicit rational arithmetic put \(U_0=V_0=0\), with \(U_t=[s^t]U,\ V_t=[s^t]V\). For \(t=1,\ldots,5\) first insert the known lower coefficients with \(U_t=V_t=0\), and set
\[
 V_t=-[s^t]C/(a-B_1).
\]
Re-evaluate \(A\) with this new \(V_t\) but \(U_t=0\), then set \(U_t=-([s^t]A+2\ind{t=1})/B_1\). Finally \(K_j^{(2)}=j![s^j]E\). The nonzero diagonal coefficients used here are exactly the two Jacobian factors. To exhibit the final simplification, put \(v_j=j![s^j]E\). Carrying out the five elimination steps in \eqref{eq:jets} symbolically over the rational function field gives
\begin{align}
 v_2&=\frac{4b(m-2)}{a m^2(m-1)},&
 v_3&=\frac{12 b^2\nu(m-4)}{a^2m^4(m-1)},\nonumber\\
 \eta_2&=\frac{\nu(m-4)(m-1)}{2(m-2)^2},&\nonumber\\[2pt]
 v_5-\frac{15}{2}\eta_2v_2v_4+15\eta_2^3v_2^4
 &=\frac{960 (b/a)^4\,\nu(D-1)(m-D-1)}
 {m^4(m-1)^3(m-2)^2}.\label{eq:pairR}
\end{align}
In particular the powers of \(m-4\) in the inferred shear do not occur in the surviving pair obstruction. Combining \eqref{eq:pairR} with \eqref{eq:lift} proves Theorem~\ref{th:main}. The recurrence operates over rational functions of \(m,D,b\); no interpolation over ring sizes or schedules is involved in \eqref{eq:pairR}.

\section{Finite controls, a bulk family, and the limits of the law}\label{sec:controls}

\paragraph{An extremal order fails at order seven.}
For \(m=5,n=2,b=1/3\) in the ascending order \(0,1,2,3,4\), equation~\eqref{eq:shear} gives \(\eta=2/3\) and \eqref{eq:main} gives \(R_5=0\). Here the full ten-state matrix gives a short exact counterexample to extrapolating that cancellation. For reproducibility, let \(M_j=[s^j]F(e^s)\), where \(F\) is the period matrix on the \(\binom mn\) unlabeled occupancy configurations. Increasing tuples serve only to index the subsets. Each gate is the identity on inactive or equally occupied endpoints. On a movable configuration its diagonal entry is \(1-b\) and its exchanged entry is \(b\), multiplied by \(e^{s\sigma}\) at the seam for displacement sign \(\sigma=\pm1\). Multiply the matrices in firing order, with earliest gate on the right. Write the Perron eigenvector and root as \(\sum v_j s^j,\sum w_j s^j\), with \(v_0=p=\one/\binom mn\), \(\one^T v_j=0\) for \(j>0\), and \(w_0=1\). Calculate successively
\begin{align*}
 z_j&=\sum_{i=1}^j M_i v_{j-i},&
 w_j&=\one^T z_j,\\
 v_j&=(I-M_0+p\one^T)^{-1}
 \left(z_j-\sum_{i=1}^j w_i v_{j-i}\right).
\end{align*}
Then \(c_j=[s^j]\psi_n=w_j-j^{-1}\sum_{i=1}^{j-1} i c_iw_{j-i}\). For this order the coefficients are
\[
 \begin{array}{c|ccccc}
 j&2&3&4&5&6\\ \hline
 c_j&3/100&3/5000&9/100000&123/25000000&-673/468750000
 \end{array}
\]
and \(c_7=-3097/31250000000\). Direct composition gives
\begin{equation}
 \psi_2(s)-\psi_2(-s-\tfrac23\psi_2(s))
   =\frac{s^7}{30000000}+O(s^8).
\end{equation}
This is one example, not a formula for the first nonzero order on every exceptional clock. At half filling, unlike this extremal-order zero, \(\psi_n(s)=\psi_n(-s)\) exactly because every configuration history has an equally likely complemented history with opposite net current.

\paragraph{Configuration-space comparison.}
The same direct rational calculation checks generic nonzero defects without using the orbitals or the density lift. In Table~\ref{tab:checks}, \(P=(0,2,1,3,4)\), \(S=(0,1,2,3,4)\), \(G=(3,2,6,1,4,0,5)\), \(G^{\mathrm{rev}}\) is the reverse list, and \(H=(0,1,3,2,4,5)\). At \(P\) the fitted shear is \(2/9\); its first failed coefficient is \(1/180000\), not \(1/3000\), which is \(R_5\).
\begin{table}[ht]
\centering
\caption{Direct seam-tilted finite-ring checks. Order and density reversals are separate controls.}\label{tab:checks}
\begin{tabular}{@{}ccccc r@{}}
\toprule
Sites \(m\)&Particles \(n\)&Strength \(b\)&Order&Descents&\(R_5\)\\ \midrule
5&2&\(1/3\)&\(P\)&2&\(1/3000\)\\
5&2&\(1/3\)&\(S\)&1&0\\
7&3&\(2/7\)&\(G\)&4&\(-256/37515625\)\\
7&4&\(2/7\)&\(G\)&4&\(256/37515625\)\\
7&3&\(2/7\)&\(G^{\mathrm{rev}}\)&3&\(256/37515625\)\\
6&3&\(3/8\)&\(H\)&2&0\\ \bottomrule
\end{tabular}
\end{table}

The one-particle control can be run with heterogeneous exchange probabilities. For six bonds in spatial order take \((1/4,2/5,3/8,2/7,1/3,3/10)\). The orders \(0,1,2,3,4,5\), \(0,2,1,4,3,5\), and \(5,4,3,2,1,0\) have \(\nu=4,0,-4\). All have variance \(1/39\), and third cumulants \(2/507,0,-2/507\), respectively. In contrast, if a bond on the triangle is repeated, firing \(0,1,0,2\) with probabilities \(1/4,1/3,1/6,1/3\), the inferred index of a single particle becomes \(1/4\). Thus the integral index of the two-contact clock cannot be assumed after an extra contact. For the open chain of Section~\ref{sec:ring}, \(N=36,b=1/3,t_j=(j\bmod 3)/3,l=17\) give \(z=0.368610065\) and per-cell envelope factor \(0.607132659\) (rounded). The direct normalized mode residual is below \(10^{-15}\).

Enumeration of the edge-simple closed trails also checks the graph ingredient of Theorem~\ref{th:scalar}. Form rows \((w_iw_j)_{i\le j}\) and compute the rank. For \(K_4\), a chain of three triangles successively sharing vertices, and two triangles linked by a bridge, one gets \(6,6,2\), respectively. The last case supplies no mixed quadratic test. For the bridged triangles example with vertices ordered \(0,1,5,2,4,3\), the gates of the form used in Section~\ref{sec:bridges} with rates \((r_0,\ldots,r_5)=(3/5,2/5,3/4,4/7,2/3,1/2)\) in vertex-label order, and extra port exchanges \(01\leftrightarrow03\) of strength \(1/5\) at \(0\), \(53\leftrightarrow03\) of strength \(1/6\) at \(3\), the covariance diagonal is \((57/1561,80/2051)\). Lowering \(r_1\) to \(1/5\) yields \((114/5117,80/2051)\); both cross covariances vanish. The independent finite-field reflections at \((0.73,-1.17)\) differ by less than \(10^{-12}\) in direct floating-point diagonalization. These finite examples check the distinction between cutting an edge and splitting a gate. They are not used to prove the classification.

\paragraph{A fixed-filling size limit.}
Tile the five phases \(0,2,1,3,4\) over \(m=5L\) bonds, firing all translates of one residue class before moving to the next. With \(n=2L,\ b=1/3\), there are \(D=2L\) cyclic descents over the whole ring. Equation~\eqref{eq:main} reduces to
\begin{equation}\label{eq:bulk}
 R_5(L)=
 \frac{36(2L-1)^2(3L-1)^2}{125(5L-4)(5L-3)(5L-2)^3(5L-1)^3}
 =\frac{1296}{48828125}L^{-4}+O(L^{-5}).
\end{equation}
It is positive for every integer \(L\ge1\). For \(L=1,2\) the values are \(1/3000,1/241920\). An independent check tilts jumps on \emph{all} bonds by their total displacement and then divides the cumulant of order \(j\) by \(m^j\). Indeed, recording sites as \(0,\ldots,m-1\), total displacement minus \(mW_N\) is the change in the sum of occupied site indices. It is bounded at fixed \(m\). Thus the scaled exponents agree, although finite-time cumulants need not agree. Quotienting by translations by five sites, with stationary mass proportional to each orbit size, gives two-particle defects
\[
 1/3000,\quad 1/259200,\quad 4/13042575,\quad
 77/1481544000\qquad (L=1,2,3,4).
\]
At \(L=2\) an independent four-particle computation gives \(K_2=2/75\), \(K_3=1/5000\), \(K_4=61/87500\), \(K_5=7141/236250000\), hence \(1/241920\) directly at the target filling.

Figure~\ref{fig:defect} places the finite checks alongside the exact size dependence.
\begin{figure}[htb]
\centering\includegraphics[width=\linewidth]{figures/finite-defect.pdf}
\caption{Exact consequences of \eqref{eq:main}, not fitted data. A: signs of \(R_5\) at every nontrivial filling and descent count for \(m=10,\ b=1/3\). The square marks \((n,D)=(4,4)\). B: each dot is \(L^4R_5(L)/c\) from \eqref{eq:bulk}, with \(c=1296/48828125\), for integer \(1\le L\le128\) (both axes logarithmic). The dashed line is the limiting ratio, one. Rings mark the independent target-filling computations at \(L=1,2\); the larger sizes plotted are formula evaluations.}\label{fig:defect}
\end{figure}

More generally for fixed homogeneous \(b\), if \(n/m\to p\) and \(D/m\to d\), then
\[
 \lim_{m\to\infty}m^4R_5=
 480\left(\frac b{1-b}\right)^4 (1-2d)d(1-d)\,p^2(1-p)^2(1-2p).
\]
A zero limit does not determine the first nonzero order. The long-time limit at each finite \(m\) comes first. Equation~\eqref{eq:bulk} is not a hydrodynamic limit of trajectories, a measurement-noise estimate, or a statement that this combination dominates \(K_5\).

\paragraph{Scope and relation to earlier work.}
Timed propagation on directed graph arcs and a pressure-root spectral condition already occur in classical transport on metric graphs \cite{barra}. In the semi-Markov comparison with direction-dependent waiting laws, reversing currents generally compares the original process with one having transposed waiting laws \cite[Thm.~6.2, Eq.~(43)]{fagg}. Relations between forward, backward or dual driven protocols and constraints on mean pumping are developed in \cite{rahav,sinitsyn,ren}. Cycle-current coordinates also have a general Markov-chain interpretation \cite{bertini}. Here the same prescribed phases apply on both traversals, and the elapsed-time difference is recovered from ordinary signed chord crossings. The cycle imbalance itself is familiar from acyclic orientation theory \cite{macauley}; a ring order invariant and equivalences between same-gate geometries are treated in \cite[App.~C]{duh}. The cumulant tensor measures that imbalance, not a complete ordering of the gates. Partial reversals have also been studied for cycle-completion observables \cite{polettini}. Loop-erased cycle counts and spanning-tree currents have different fluctuation laws \cite{jiang}. The bridge result here applies to signed chord counts with labeled ports, not to a loop-erasure convention. Likewise the block structure recoverable from a quantum-graph Bloch spectrum \cite{rueck} is not a classification over families of stochastic scatterers.

Bondwise sequential exclusion, uniform canonical weights and zero mean current are not new features \cite[Sec.~IV]{chatterjee}. Integrable discrete-time exclusions and Floquet updates are developed in \cite{crampe,vanicat}. Stationary current cumulants on continuously evolving rings have been calculated for symmetric and partially asymmetric exclusion \cite{appert,prolhac}. A density-polynomial method for current moments occurs in symmetric exclusion on the infinite line with a step initial law \cite{derrida}. Here the density-polynomial reduction survives the nonlinear shear inferred from the lower cumulants, and its remaining pair amplitude resolves the clock dependence of an explicit finite-ring observable. No claim of a new integrable gate is needed.

A snapshot drawn at any fixed phase has the uniform canonical law regardless of the order. The results concern signed temporal transport measured over many periods under a specified external clock. During an isolated continuous-time pulse the net transport is determined by the endpoint occupation change; it is not the unsigned number of all microscopic jumps. Reversible gates in common equilibrium do not imply that implementing the external clock has zero thermodynamic cost. The homogeneous fifth-order formula is not asserted for arbitrary inhomogeneous strengths, random schedules, correlated exchanges, extra contacts, noncanonical preparations, or interacting particles on general event graphs. Failure of this scalar same-clock identity does not exclude other fluctuation relations.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP.ai, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Generative AI assisted with mathematical derivations, literature analysis, critique, and manuscript preparation. Astra 6.2 Ultra assisted with the present manuscript draft. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}